\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tikz,microtype,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Positive square energy above the unicyclic threshold},
  pdfauthor={Obinna Okechukwu},
  pdfsubject={Spectral graph theory},
  pdfkeywords={positive square energy, Hermitian adjacency matrix, vertex deletion, Randic index}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\re}{Re}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\fnorm}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:#1}}}
\title{Positive square energy above the unicyclic threshold}
\author{Obinna Okechukwu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $s^+(G)$ be the sum of the squares of the positive adjacency
eigenvalues of a graph $G$. We prove that $s^+(G)>n+1/16$ for every
connected graph on $n$ vertices with at least $n+1$ edges. This proves a stronger version of the bound conjectured by
Akbari, Kumar, Mohar, Pragada and Zhang. The same estimate holds for zero-diagonal
Hermitian matrices on such graphs when the edge moduli are at least one
and every triangle product has nonnegative real part. We allow arbitrary
weighted bipartite graphs at the vertices so that a leaf can be removed
without changing the matrix. Increasing the surviving edge moduli before
rescaling gives an estimate for the sum over all vertex deletions.
For connected graphs, equality $s^+(G)=n$ holds precisely for
bipartite unicyclic graphs. We also obtain sharp bounds on
$\sqrt{s^+(G)}/R(G)$, where $R(G)$ is the Randi\'c index.
For connected graphs with exactly two simple cycles, the infimum
of $s^+(G)-n$ is $5-2\sqrt5$.
\end{abstract}



\section{Introduction}\label{sec:intro}

For a finite simple graph $G$ on $n$ vertices, let $A(G)$ be its
adjacency matrix and $\lambda_1,\ldots,\lambda_n$ its eigenvalues
counted with multiplicity. Put
\[
 s^+(G)=\sum_{\lambda_j>0}\lambda_j^2,\qquad
 s^-(G)=\sum_{\lambda_j<0}\lambda_j^2.
\]
Write $m=|E(G)|$. A tree has $s^+=n-1$, and even
with $m=n$ the pentagon has $s^+=7-\sqrt5<5$. Akbari, Kumar, Mohar,
Pragada and Zhang~\cite[Conjecture~1.2]{akmpz} asked whether $m\ge n+1$
forces $s^+(G)\ge n$ for every connected graph.

\begin{theorem}\label{thm:ordinary}
Every connected simple graph $G$ with $m\ge n+1$ satisfies
\[
                           s^+(G)>n+\frac1{16}.
\]
\end{theorem}

For a Hermitian matrix $A$ define $s^\pm(A)$ by the same spectral
sums, so $s^-(A)=s^+(-A)$. Its support graph has one vertex for each
index and an edge $uv$ for each nonzero entry $A_{uv}$ with $u\ne v$.
We use the following form of the theorem because the comparison of
different vertex deletions changes the edge moduli.

\begin{theorem}\label{thm:hermitian}
Let $A$ be an $n\times n$ Hermitian matrix with zero diagonal and
connected support graph $G$ having $m\ge n+1$ edges. Suppose that
\begin{equation}\label{eq:hyp}
 |A_{uv}|\ge1\quad(uv\in E(G)),\qquad
 \re(A_{uv}A_{vw}A_{wu})\ge0\quad(uvw\text{ a triangle of }G).
\end{equation}
Then $s^+(A)>n+1/16$.
\end{theorem}

Reversing a triangle conjugates its product. For a signing, the second
condition in~\eqref{eq:hyp} requires product $+1$ on each triangle.
It cannot be omitted in general. For $n\ge4$ the all-negative signing of $K_n$
has matrix $I-\mathbf 1\mathbf 1^*$, where $\mathbf 1$ is the all-ones
column. Its eigenvalues are $1-n$ and $n-1$ copies of $1$, so its
positive square energy is $n-1$. On triangle-free supports the theorem
applies to both $A$ and $-A$. Some normalization is needed,
since $s^+(\alpha A)=\alpha^2s^+(A)$ for every $\alpha>0$.

For a connected graph let $k=m-n+1$ be its cycle rank. The trichotomy
in Table~\ref{tab:rank} uses $\delta=\sqrt5-2$ and, when $k=1$, the
length $\ell$ of the unique cycle.

\begin{corollary}\label{cor:ordinary}
For ordinary connected graphs the bounds in Table~\ref{tab:rank} hold.
In particular, $s^+(G)=n$ exactly for bipartite unicyclic graphs, and
every connected graph containing a triangle satisfies $s^+(G)>n$.
\end{corollary}

\begin{table}[ht]
\centering
\caption{Positive square energy of an ordinary connected graph.}\label{tab:rank}
\smallskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}cll@{}}
\toprule
Cycle rank & Graph or cycle length & Positive square energy\\
\midrule
$0$ & Tree & $s^+=n-1$\\
$1$ & $\ell\equiv1\pmod4$ & $n-\delta\le s^+<n$\\
$1$ & $\ell$ even & $s^+=n$\\
$1$ & $\ell\equiv3\pmod4$ & $s^+>n$\\
$\ge2$ & All graphs & $s^+>n+1/16$\\
\bottomrule
\end{tabular*}
\end{table}

The last two assertions of Corollary~\ref{cor:ordinary} answer
Conjectures~9.3 and~9.4 of~\cite{akmpz}. Ning and Zeng~\cite[Theorem~1.2]{nz}
proved the sign rule in rank one. Akbari, Hu and Liu~\cite[Lemma~3.3]{ahl}
gave the lower bound $n-\delta$ in that case. In rank at least two
they proved $s^+\ge n$ for $2$-connected graphs
\cite[Theorem~3.4]{ahl2} and, more generally, for graphs of minimum
degree at least two~\cite[Theorem~1.1]{ahl}. Their latter paper gives the stronger
bound $s^+>n+1/9$ for $2$-connected noncycles~\cite[Lemma~3.1]{ahl}.
Theorem~\ref{thm:ordinary} gives a uniform gap also in the presence of
cut vertices and leaves.

For general connected graphs Liu, Tang and Zhang~\cite[Theorem~1.2]{ltz}
proved the conjecture of Elphick, Farber, Goldberg and Wocjan
\cite[Conjecture~1]{efgw} that $\min\{s^+,s^-\}\ge n-1$.
Hu, Liu and Wang~\cite[Theorem~1.1]{hlw} characterized equality,
which for $s^+$ occurs precisely on trees. Hu and Han
\cite[Theorem~1.1 and Corollary~1.2]{hh} obtained the two bounds for
every signing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  base/.style={line width=.72pt},
  vertex/.style={circle,fill=black,inner sep=1.55pt},
  junction/.style={circle,fill=black,inner sep=2.15pt},
  graphlabel/.style={font=\footnotesize}]
\begin{scope}[shift={(-4.85,0)}]
 \draw[base] (90:.76)--(162:.76)--(234:.76)--(306:.76)--(18:.76)--cycle;
 \foreach \a in {90,162,234,306,18}{\node[vertex] at (\a:.76) {};}
 \node[graphlabel] at (0,-1.03) {One cycle};
\end{scope}
\begin{scope}
 \foreach \s in {-1,1}{
  \begin{scope}[shift={(\s*1.25,0)},xscale=-\s]
   \draw[base] (0:.69)--(72:.69)--(144:.69)--(216:.69)--(288:.69)--cycle;
   \foreach \a in {72,144,216,288}{\node[vertex] at (\a:.69) {};}
  \end{scope}}
 \draw[base] (-.56,0)--(.56,0);
 \foreach \x in {-.56,.56}{\node[junction] at (\x,0) {};}
 \node[graphlabel] at (0,-1.03) {Two cycles joined by a bridge};
\end{scope}
\begin{scope}[shift={(4.85,0)}]
 \foreach \y in {-.66,0,.66}{
  \draw[base] (-1.25,0)--(-.46,\y)--(.46,\y)--(1.25,0);
  \foreach \x in {-.46,.46}{\node[vertex] at (\x,\y) {};}
 }
 \foreach \x in {-1.25,1.25}{\node[junction] at (\x,0) {};}
 \node[graphlabel] at (0,-1.03) {Three paths with common ends};
\end{scope}
\end{tikzpicture}
\caption{A graph of rank one and two graphs of rank two.
The larger dots mark the vertices of degree three.}\label{fig:cores}
\end{figure}

Removing a leaf can change the eigenvalues throughout the spectrum.
We keep its edge in the matrix and count it in a rooted bipartite graph.
This leads to an infimum over attachments. Rooted gluing already occurs
in~\cite[Lemma~3.2]{akmpz}, and Liu, Tang and Zhang average over
vertex deletions in the proof of~\cite[Theorem~2.1]{ltz}.
In Section~\ref{sec:deletion} we increase each surviving edge modulus
by the same amount before rescaling. The difference between the
multiplicities of diagonal and off-diagonal blocks then gives
Lemma~\ref{lem:both}.

Section~\ref{sec:phase} estimates cycles and compares the two sides of
a cut vertex by replacing one side with two bipartite copies of its
interior. Section~\ref{sec:gap} combines these estimates with deletion
counts. Figure~\ref{fig:cores} illustrates the distinction in rank two
between a graph with a cut vertex and three paths with common ends.
Section~\ref{sec:randic} treats the Randi\'c inequalities of
Elphick and Aouchiche~\cite[Conjectures~7 and~8]{ea}.
Only the lower bound in Theorem~\ref{thm:ratio} uses the estimate for
graphs with more than one independent cycle. In
Proposition~\ref{prop:two} we determine the infimum of $s^+(G)-n$
for connected graphs with exactly two simple cycles.

\section{Bipartite attachments and vertex deletion}\label{sec:deletion}

Let $G$ now be any finite simple graph, possibly disconnected. Give it
a Hermitian matrix $A$ with zero diagonal, support exactly $G$ and
entries satisfying~\eqref{eq:hyp}. At each $v\in V(G)$ identify $v$
with the root of a separate finite bipartite graph on a vertex set $I_v$.
A single root is allowed. Each attachment has a zero-diagonal Hermitian
adjacency matrix with no lower bound on the edge moduli.
We allow components disjoint from the root. There are no edges between
distinct groups $I_u,I_v$ except the original edges between their roots.

Write $L$ for the full matrix. For each edge we count its squared
modulus once. Let $W_v$ be the sum over attachment edges in $I_v$, and put
\[
 W=\sum_v W_v,\qquad M=\sum_{uv\in E(G)}|A_{uv}|^2,\qquad
 F_G(L)=s^+(L)-W,\qquad f(G)=\inf_L F_G(L).
\]
A choice of weights and attachments will be called a realization
of $G$. The infimum ranges over all realizations, including all
finite attachment sizes. For the empty graph take $f(\varnothing)=0$.

Conjugation by a diagonal matrix with signs $+1,-1$ on the two
colour classes negates a bipartite Hermitian adjacency matrix.
Its positive square energy is therefore half the trace of its square.
If $G$ is bipartite then so is the full graph, giving $F_G(L)=M$
and $f(G)=m$. If $v$ is a leaf with neighbour $u$, move $I_v$ and
the edge $uv$ into the attachment at $u$. The enlarged attachment is
bipartite, $L$ stays fixed, and $W$ increases by $|A_{uv}|^2$. Hence
\begin{equation}\label{eq:leaf}
                    f(G)\ge 1+f(G-v).
\end{equation}

\subsection{A trial matrix on an induced subgraph}

For a Hermitian matrix $L$ let $L_+,L_-$ be its positive and negative
parts, both positive semidefinite, with $L=L_+-L_-$ and $L_+L_-=0$.
Write $\fnorm{\cdot}$ for the Frobenius norm. The distance formula
used by Zhang~\cite[Lemma~3.1 and Section~4]{zhang} for ordinary graphs
has the same proof over the complex numbers. For $Y\succeq0$,
\[
 \fnorm{L+Y}^2-s^+(L)
   =\fnorm{Y-L_-}^2+2\tr(L_+Y)\ge0,
\]
since $\tr(L_+Y)=\tr(Y^{1/2}L_+Y^{1/2})\ge0$. Taking $Y=L_-$ gives
\begin{equation}\label{eq:cone}
                 s^+(L)=\min_{Y\succeq0}\fnorm{L+Y}^2.
\end{equation}

Fix a realization $L$, take $Y=L_-$ and put $P=L+Y=L_+$.
Denote blocks on $I_u\times I_v$ by subscripts $uv$, and set
\[
 r_v=\fnorm{P_{vv}}^2-W_v,\qquad
 \xi_{uv}=\fnorm{P_{uv}}\quad(u\ne v).
\]
The restriction $Y_{vv}$ is feasible in~\eqref{eq:cone} for $L_{vv}$,
whose positive square energy is $W_v$. Thus $r_v\ge0$ and
\begin{equation}\label{eq:cost}
 F_G(L)=\sum_v r_v+2\sum_{\{u,v\}\subseteq V(G)}\xi_{uv}^2 .
\end{equation}
In particular $0\le f(G)\le s^+(G)$, using unit positive weights and
trivial attachments for the upper bound. Dividing a restriction of $L$
by $1+h$ could reduce a unit edge modulus below one. Increasing the
base moduli by $h$ first preserves admissibility.

\begin{lemma}\label{lem:trial}
For $S\subseteq V(G)$ and $h\ge0$ we have
\begin{equation}\label{eq:trial}
 (1+h)^2 f(G[S])
 \le \sum_{v\in S} r_v+
  2\sum_{\{u,v\}\subseteq S}
     \bigl(\xi_{uv}+h\mathbf 1_{\{uv\in E(G)\}}\bigr)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Restrict $L$ and $Y$ to the groups indexed by $S$, obtaining $L_S,Y_S$.
For each surviving base edge add $hA_{uv}/|A_{uv}|$ at the root entry
$uv$ and its conjugate at $vu$. Let $E_h$ be the matrix of these
increments. The matrix $(L_S+E_h)/(1+h)$ is admissible for $G[S]$,
since $(|A_{uv}|+h)/(1+h)\ge1$ and every triangle product is multiplied
by a positive real number. Its attachment cost is
$\sum_{v\in S}W_v/(1+h)^2$. Using $Y_S/(1+h)\succeq0$ in~\eqref{eq:cone}
gives
\[
 (1+h)^2 f(G[S])
 \le \fnorm{L_S+Y_S+E_h}^2-\sum_{v\in S}W_v .
\]
Only a single entry changes in each block corresponding to an ordered
edge. The triangle inequality in that block gives~\eqref{eq:trial}.
\end{proof}

\subsection{Two sums over deletions}

Deleting a group leaves a diagonal block in $n-1$ of the restrictions
and an off-diagonal block in $n-2$. Summing over fewer deletions gives
a second estimate in which the pairs inside the chosen set are counted
twice among the removed pairs.

\begin{lemma}\label{lem:both}
If $n\ge3$, $m>0$ and $D=2m(n-2)$, then
\begin{equation}\label{eq:global}
 \sum_{v\in V(G)} f(G-v)
 \le (n-1)\frac{D f(G)}{D+f(G)} .
\end{equation}
For every $U\subseteq V(G)$, with $e(U)=|E(G[U])|$, we have
\begin{equation}\label{eq:local}
 \sum_{v\in U}\bigl(f(G)-f(G-v)\bigr)
 \ge \frac{16}{9} f(G[U])-\frac49 e(U).
\end{equation}
\end{lemma}
\begin{proof}
First sum~\eqref{eq:trial} over all $S=V(G)\setminus\{v\}$ with
the same $h$. For an edge with block norm $\xi$ use
\[
 (n-1)\xi^2+(n-1)(n-2)h^2-(n-2)(\xi+h)^2
        =\bigl(\xi-(n-2)h\bigr)^2\ge0 .
\]
For nonedges use $(n-2)\xi^2\le(n-1)\xi^2$. By~\eqref{eq:cost},
\[
 (1+h)^2\sum_v f(G-v)\le(n-1)\bigl(F_G(L)+Dh^2\bigr).
\]
The left side is independent of $L$. Take the infimum at fixed $h$,
then set $h=f(G)/D$ to obtain~\eqref{eq:global}.

For the local bound use the unscaled trials on the deletions of
vertices in $U$ and a separate trial with parameter $h$ on $G[U]$.
Subtracting the deletion bounds from $|U|F_G(L)$ gives
\begin{align*}
 |U|F_G(L)-\sum_{v\in U}f(G-v)
 &\ge \sum_{v\in U} r_v+
    4\sum_{\{u,v\}\subseteq U}\xi_{uv}^2
    +2\sum_{\substack{u\in U\\v\notin U}}\xi_{uv}^2\\
 &\ge (1+h)^2 f(G[U])-4h^2 e(U).
\end{align*}
The second line uses~\eqref{eq:trial} on $U$, since
$2(\xi+h)^2\le4\xi^2+4h^2$. Take the infimum over $L$ in this
combined inequality. For a forest $G[U]$ we have $f(G[U])=e(U)$,
so the coefficient to maximize is $(1+h)^2-4h^2$. Its maximum
occurs at $h=1/3$, giving~\eqref{eq:local} for all $U$.
\end{proof}

\section{Cycles and cut vertices}\label{sec:phase}

The integral for $s^+$ used by Ning and Zeng~\cite[Lemma~2.4]{nz}
separates the squared edge weights from a determinant argument.
The subtraction of $W$ in $F_G$ then leaves precisely the base
edge weights in the first term. This permits comparisons between
matrices of different orders.

\subsection{The determinant argument}

For $t>0$ define
\[
 \Theta_L(t)=\sum_{\lambda\in\operatorname{spec}(L)}
                      \arctan(\lambda/t),
\]
where eigenvalues are repeated according to multiplicity and each
arctangent lies in $(-\pi/2,\pi/2)$. This is the continuous argument
of $\det(tI+\ii L)$ tending to zero at infinity. It need not be the
principal argument of the determinant.

\begin{lemma}\label{lem:phase}
For every realization $L$ on $G$,
\begin{equation}\label{eq:phase}
       F_G(L)=M-\frac2\pi\int_0^\infty t\Theta_L(t)\dd t .
\end{equation}
\end{lemma}
\begin{proof}
For a nonzero real number $\lambda$, integration by parts gives
\begin{align*}
 \int_0^\infty \bigl(t\arctan(\lambda/t)-\lambda\bigr)\dd t
 &=\left[\frac{t^2}2\arctan(\lambda/t)-\frac{\lambda t}2
        -\frac{\lambda|\lambda|}2\arctan(t/|\lambda|)\right]_0^\infty\\
 &=-\frac{\pi}{4}\lambda|\lambda|.
\end{align*}
The integrand is bounded at zero and is $O(t^{-2})$ at infinity.
The identity also holds for $\lambda=0$. Summing cancels the linear
terms since $\tr L=0$. Thus the integral in~\eqref{eq:phase} equals
$-\pi(s^+(L)-s^-(L))/4$. Now use
$s^+(L)+s^-(L)=\tr L^2=2(M+W)$.
\end{proof}

Suppose a set of vertices meets the rest of the graph only through
one root. Write $C$ for the matrix on that set, excluding the root,
and $b$ for the root column restricted to the set. Taking the Schur
complement of $tI+\ii C$ removes a factor $\det(tI+\ii C)$ from the
determinant and adds to the root diagonal the quantity
\begin{equation}\label{eq:schur}
 z=b^*(tI+\ii C)^{-1}b
   =t b^*(t^2I+C^2)^{-1}b
        -\ii b^*C(t^2I+C^2)^{-1}b .
\end{equation}
The plus sign in the diagonal increment comes from the two factors
$\ii$ in the off-diagonal blocks. Both quadratic forms on the right
are real, since $C$ commutes with $(t^2I+C^2)^{-1}$, and $\re z\ge0$.

If the support of $C$ is bipartite, spectral symmetry gives
$\det(tI+\ii C)>0$. The matrix $(t^2I+C^2)^{-1}$ preserves the coordinate
subspace of each colour class, while $C$ maps each subspace into the
other. Thus $z$ is real if $b$ is supported on one class, as happens for
the interior of every attachment.
Eliminating all attachment interiors leaves, up to a positive real
determinant factor, the matrix
\begin{equation}\label{eq:diagonal}
                 \diag(a_v(t):v\in V(G))+\ii A,\qquad a_v(t)\ge t .
\end{equation}

\subsection{One cycle}

For $x>0$ let
\[
       \Phi(x)=\arctan\frac{2}{x^5+5x^3+5x}.
\]
We compare the argument for an odd cycle with the argument $\Phi$
of the ordinary pentagon. The geometric mean of the edge moduli sets
the scale of this comparison.

\begin{lemma}\label{lem:cycle}
Let $G=C_\ell$ be an odd cycle. Let $w_e$ be its edge moduli,
$g=(\prod_e w_e)^{1/\ell}$ and $p$ the product of the entries in one
direction around it. The sign of $\Theta_L(t)$ for every $t>0$ is the
sign of $(-1)^{(\ell-1)/2}\re p$. If $\ell\ge5$, then
\begin{equation}\label{eq:comparison}
             |\tan\Theta_L(t)|\le \tan\Phi(t/g),
 \qquad     |\Theta_L(t)|\le \Phi(t/g).
\end{equation}
Consequently $F_G(L)\ge(\ell-\delta)g^2$ for $\ell\ge5$,
and $F_G(L)\ge M$ for $\ell=3$.
\end{lemma}
\begin{proof}
In the determinant of~\eqref{eq:diagonal}, a transposition on $e$
contributes $w_e^2$. The only permutations with cycles of length at
least three are the two orientations of the whole cycle. Since $\ell$
is odd their signs are positive. The determinant is therefore
\begin{equation}\label{eq:match}
 B_\ell(t)+2\ii^\ell\re p,\qquad
 B_\ell(t)=\sum_{Q}\prod_{e\in Q} w_e^2
                      \prod_{v\notin V(Q)}a_v(t),
\end{equation}
where $Q$ runs over matchings and $V(Q)$ consists of the covered
vertices. The real part is positive, so the continuous argument is
the principal one. This proves the sign assertion. On a triangle
\eqref{eq:hyp} gives $\Theta_L(t)\le0$, and~\eqref{eq:phase} gives
the stated bound.

Suppose $\ell\ge5$. Write
$B_\ell^0(x)=\sum_Q x^{\ell-2|Q|}$ for the sum with unit weights
and constant diagonal $x$. Replace all $a_v(t)$ by their lower bound
$t$. For a matching $Q$ of size $j$, let $\tau$ be rotation by one
vertex. Each edge occurs $j$ times among the $\ell$ rotations, counted
with repetitions. Hence
\[
 \frac1\ell\sum_{r=0}^{\ell-1}
     t^{\ell-2j}\prod_{e\in\tau^r Q}w_e^2
 \ \ge\ t^{\ell-2j}\left(\prod_e w_e^{2j}\right)^{1/\ell}
 =g^\ell(t/g)^{\ell-2j}.
\]
Each rotation permutes the matchings. Summing over $Q$ gives
$B_\ell(t)\ge g^\ell B_\ell^0(t/g)$.

Subdivide one edge of a cycle twice. A matching using that edge takes
the two outer edges of the replacement path, and a matching omitting
it takes the middle edge. This injection preserves the number of
uncovered vertices. Iterating from length five gives
\[
 B_\ell^0(x)\ge B_5^0(x)=x^5+5x^3+5x .
\]
Since $|\re p|\le g^\ell$, formula~\eqref{eq:match} proves
\eqref{eq:comparison}. It also identifies $\Phi$ with $\Theta_{A(C_5)}$.

On the pentagon, the vector with coordinates
$\exp(2\pi\ii jr/5)$ for $0\le r\le4$ has eigenvalue
$2\cos(2\pi j/5)$ for $0\le j\le4$. The positive eigenvalues are
$2$ and two copies of $(\sqrt5-1)/2$, so by~\eqref{eq:phase}
\[
 \frac2\pi\int_0^\infty x\Phi(x)\dd x=5-s^+(C_5)=\delta.
\]
With $t=gx$, the loss from $M$ in~\eqref{eq:phase} is at most
$\delta g^2$. The arithmetic--geometric mean inequality gives
$M=\sum_e w_e^2\ge\ell g^2$.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:unicyclic}
If $G$ is connected and unicyclic, then $f(G)\ge n-\delta$.
If its cycle is even or is a triangle, then $f(G)\ge n$.
For an ordinary unicyclic graph with odd cycle length $\ell$,
the sign of $n-s^+(G)$ is $(-1)^{(\ell-1)/2}$.
\end{corollary}
\begin{proof}
Move the trees off the unique cycle into the attachments one leaf
at a time. By~\eqref{eq:leaf}, the lower bound for $f$ increases by
at least one per leaf when we reverse the operation. Apply bipartiteness
or Lemma~\ref{lem:cycle} with $g\ge1$. For the sign assertion keep the
ordinary matrix fixed throughout. At the end $M=\ell$, $W=n-\ell$
and $p=1$. The argument in~\eqref{eq:phase} has the stated strict
sign at every $t>0$.
\end{proof}

The restriction to ordinary graphs in the sign rule matters.
For a Hermitian triangle with $A_{12}=A_{23}=1$ and $A_{31}=\ii$,
the product has zero real part. Formula~\eqref{eq:match} gives
$\Theta_A(t)=0$ and hence $s^+(A)=3$.

\subsection{Comparison at a cut vertex}

At a cut vertex the increment~\eqref{eq:schur} can have an imaginary
part even if the eliminated graph is bipartite. Its real part can be
retained by a single choice of attachment valid for every $t$.

\begin{lemma}\label{lem:copies}
Let $G=B\cup H$, where $V(B)\cap V(H)=\{u\}$ and $B-u$ is bipartite.
Allow $H$ to consist of $u$ alone. Keep the attachment at $u$ on
the $H$ side. Let $C$ be the matrix on $B-u$ and its attachments,
and put $z=x+\ii y$ as in~\eqref{eq:schur} for its incidence column
$b$ at $u$. For each $L$ there is a realization $L'$ on $H$ with
the original base weights of $H$ such that
\begin{equation}\label{eq:cutphase}
 \Theta_L(t)-\Theta_{L'}(t)\le\frac{\max\{y,0\}}{t+x}
                          \qquad(t>0).
\end{equation}
\end{lemma}
\begin{proof}
The support of $C$ is bipartite. Split $b=b_0+b_1$ by its two
colour classes. At $u$ adjoin two disjoint copies of this interior,
with incidence columns $b_0$ and $b_1$, respectively. Each copy can
be coloured with its neighbours of $u$ opposite $u$. Together with
the old attachment they form a bipartite attachment. By the two
support properties following~\eqref{eq:schur}, their total increment is
\[
 \sum_{j=0}^1 b_j^*(tI+\ii C)^{-1}b_j
       =t b^*(t^2I+C^2)^{-1}b=x .
\]
In particular the construction of $L'$ is independent of $t$.

In both determinants eliminate the common part on the $H$ side
other than $u$, including the interior of the old attachment at $u$.
Let $q$ be the resulting diagonal at $u$ before adding the contribution
from the $B$ side. Formula~\eqref{eq:schur} gives $\re q\ge t$ even
when the common part is not bipartite. Its determinant cancels in
the quotient and the copies of $C$ contribute positive real factors.
Thus
\[
 \Theta_L(t)-\Theta_{L'}(t)
       =\arg(q+x+\ii y)-\arg(q+x).
\]
Both scalars lie in the open right half-plane. Their principal
arguments tend to zero at infinity, since all increments in
\eqref{eq:schur} are $O(1/t)$. Continuity therefore makes this
identity exact, without a multiple of $2\pi$. For $a>0$ the derivative
of $\arg(a+\ii s)$ in $s$ is $a/(a^2+s^2)$, between $0$ and $1/a$.
Apply this with $a=\re q+x\ge t+x$.
\end{proof}

Only $y>0$ can give a loss in~\eqref{eq:cutphase}. On at most four
vertices the triangle signs rule this out. For a longer cycle we can
integrate the pentagon bound.

\begin{lemma}\label{lem:glue}
Under the hypotheses of Lemma~\ref{lem:copies},
\begin{align}
 f(G)&\ge f(H)+|E(B)| &&\text{if } |V(B)|\le4,
                                                  \label{eq:tiny}\\
 f(G)&\ge f(H)+\ell-\frac25 &&\text{if } B=C_\ell.
                                                  \label{eq:glue}
\end{align}
\end{lemma}
\begin{proof}
Consider $B$ alone with the same attachments away from $u$ and a
trivial one at $u$. Its determinant is $\det(tI+\ii C)(t+z)$.
The first factor is positive. If instead we eliminate just the
attachment interiors, the diagonal in~\eqref{eq:diagonal} has
$a_u(t)=t$. For $|V(B)|\le4$ the only imaginary terms in its
determinant come from triangles. Each pair of orientations contributes
$-2\ii$ times the real part of the triangle product, multiplied by
the remaining diagonal entry if there is one. Transpositions are real
and opposite orientations of a four-cycle have real sum. Hence $y\le0$
by~\eqref{eq:hyp}. For an even cycle $y=0$ by bipartiteness.

Write $M_B=\sum_{vw\in E(B)}|A_{vw}|^2$. Subtraction of the two
identities~\eqref{eq:phase} gives
\begin{equation}\label{eq:difference}
 F_G(L)-F_H(L')=M_B-\frac2\pi\int_0^\infty
              t\bigl(\Theta_L(t)-\Theta_{L'}(t)\bigr)\dd t .
\end{equation}
The possibly different attachment costs have already cancelled from
each identity. For $y\le0$ throughout, Lemma~\ref{lem:copies} gives
a lower bound of $M_B\ge |E(B)|$.

For an odd cycle of length $\ell\ge5$, the argument on $B$ alone is
$\arg(t+z)$. By~\eqref{eq:comparison}, with $g$ as in
Lemma~\ref{lem:cycle},
\[
 \frac{|y|}{t+x}\le\tan\Phi(t/g)
          \le\frac{2}{5(t/g)(1+(t/g)^2)} .
\]
Thus the integral term, including its coefficient in~\eqref{eq:difference},
is at most
\[
 \frac{4g^2}{5\pi}\int_0^\infty\frac{\dd s}{1+s^2}=\frac25g^2 .
\]
Since $M_B\ge\ell g^2$ and $g\ge1$, we obtain
$F_G(L)\ge f(H)+(\ell-2/5)g^2\ge f(H)+\ell-2/5$.
Taking the infimum gives both comparisons.
\end{proof}

For example, in the diamond $K_4-e$ take $u$ of degree three,
$B=K_4-e$ and $H=\{u\}$. Deleting $u$ leaves a three-vertex path, so
\eqref{eq:tiny} gives $f(K_4-e)\ge5$.

\section{Proof of the gap}\label{sec:gap}

Put $c=1/16$. We prove the stronger assertion
\begin{equation}\label{eq:strong}
 f(G)>n+c\qquad\text{for every connected $G$ of cycle rank $k\ge2$}.
\end{equation}
Suppose it fails and choose a counterexample of least order $n$.
This choice is made among graphs, with no assumption that any
realization attains $f(G)$. By~\eqref{eq:leaf}, deleting a leaf would
give a smaller counterexample of the same rank. Thus every degree
$d_v$ is at least two. Whenever $G-v$ is connected and has cycle rank
at least two, minimality gives
\begin{equation}\label{eq:strict}
            f(G)-f(G-v)<(n+c)-(n-1+c)=1.
\end{equation}

\subsection{Excluding cut vertices}

On one side of a cut, the strict bound~\eqref{eq:strict} may hold
at every vertex other than the cut vertex. The local deletion estimate
then restricts the size of that side.

\begin{lemma}\label{lem:smallset}
Let $U$ be a nonempty vertex set such that $G[U]$ is connected and
\eqref{eq:strict} holds for every $v\in U$. Then $G[U]$ is a tree
on at most three vertices.
\end{lemma}
\begin{proof}
If $G[U]$ contains a cycle, a shortest one is induced. On its vertex
set $S$, of size $\ell$, inequality~\eqref{eq:local} and
Corollary~\ref{cor:unicyclic} give
\[
 \sum_{v\in S}\bigl(f(G)-f(G-v)\bigr)
 \ge\frac43\ell-\frac{16}{9}\delta>\ell ,
\]
since $\ell\ge3$ and $\delta<1/4$. This contradicts~\eqref{eq:strict}.
For a tree, $f(G[U])=e(U)=|U|-1$. Now~\eqref{eq:local} gives
$4(|U|-1)/3<|U|$, or $|U|<4$.
\end{proof}

\begin{lemma}\label{lem:nocut}
The minimal counterexample has no cut vertex.
\end{lemma}
\begin{proof}
Suppose $u$ is a cut vertex. For a component of $G-u$ with vertex
set $U$, put $B=G[U\cup\{u\}]$ and $H=G-U$. Both are connected.
Their ranks add to $k$, by counting edges and vertices. Each component
of $G-u$ together with $u$ has positive rank, since a tree on that side
would have a leaf other than $u$, also a leaf in $G$.

At least one such $B$ has rank at most $k/2$. Among all choices of
$u,U$ with this property take one minimizing $|U|$. Then $G-v$ is
connected for every $v\in U$. Indeed, otherwise a component of $G-v$
avoiding $u$ has vertex set $U'\subseteq U\setminus\{v\}$.
The graph induced by $U'\cup\{v\}$ is a connected subgraph of $B$,
so its rank is at most that of $B$, contrary to the choice of $U$.
Here rank is monotone for connected subgraphs because a spanning tree
of the smaller graph extends to one of the larger graph.

If $k=2$, both $B$ and $H$ are unicyclic. The graph $B$ has no cut
vertex, since $B-u$ is connected and a cut at any $v\in U$ would
disconnect $G-v$. Thus $B$ is a cycle. By~\eqref{eq:glue} and
Corollary~\ref{cor:unicyclic},
\[
 f(G)\ge |V(H)|-\delta+|V(B)|-\frac25
       = n+1-\delta-\frac25>n+c .
\]
If $k\ge3$, the rank of $H$ is at least $\lceil k/2\rceil\ge2$.
Every $G-v$ with $v\in U$ contains $H$, so~\eqref{eq:strict}
holds on $U$. Lemma~\ref{lem:smallset} makes $B-u$ a tree of order
at most three. By~\eqref{eq:tiny} and minimality,
\[
 f(G)\ge f(H)+|E(B)|>|V(H)|+c+|U|=n+c,
\]
where $|E(B)|\ge|U|$ by connectedness. Both cases are impossible.
\end{proof}

\subsection{The sum of the deletion bounds}

Every $G-v$ is now connected, of cycle rank
\begin{equation}\label{eq:rank}
                k_v=(m-d_v)-(n-1)+1=k+1-d_v .
\end{equation}
Minimality gives the lower bound $n-1+c$ for $f(G-v)$ when $k_v\ge2$.
To include the other deletions, set
\[
 \varepsilon_v=
 \begin{cases}
  1+c & k_v=0,\\
  c & k_v=1\text{ with an even cycle or a triangle},\\
  c+\delta & k_v=1\text{ with an odd cycle of length at least five},\\
  0 & k_v\ge2.
 \end{cases}
 \qquad
 \Lambda=\sum_v\varepsilon_v.
\]
For $k_v=0$ the tree has $n-2$ edges. For $k_v=1$ use
Corollary~\ref{cor:unicyclic}. Thus $f(G-v)\ge n-1+c-\varepsilon_v$
in every case. Put $X=n+c$. Since $s\mapsto Ds/(D+s)$ is increasing
for $s\ge0$, the global inequality~\eqref{eq:global} gives
\begin{align}
 n(n-1+c)-\Lambda
   &\le\sum_v f(G-v)\le (n-1)\frac{DX}{D+X},\notag\\
 \Lambda&\ge c+\frac{(n-1)X^2}{2m(n-2)+X} .\label{eq:loss}
\end{align}
In particular some deletion leaves a tree or a unicyclic graph.
When $k\ge3$, every such deletion removes a vertex of degree at least
$k$, so the degree sum limits their number. When $k=2$, we will count
the deletions that leave long odd cycles.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:large}
The minimal counterexample cannot have $k\ge3$.
\end{lemma}
\begin{proof}
Let $N_j$ count vertices of degree $j$. By~\eqref{eq:rank} only
degrees $k+1$ and $k$ contribute to $\Lambda$.
The degree sum and the minimum degree give
\[
 (k-1)N_{k+1}+(k-2)N_k\le\sum_v(d_v-2)=2(k-1),
 \qquad N_{k+1}+\tfrac12 N_k\le2 .
\]
Here $(k-2)/(k-1)\ge1/2$. Some vertex has degree at least $k$,
so $k\le n-1$ and $m=n+k-1\le2n-2$.
Also $c+\delta<3/10$, since $\sqrt5<179/80$.

If $N_{k+1}=0$, then $N_k\le4$ and $\Lambda\le4(c+\delta)<6/5$. Since
$X^2/(D+X)$ is strictly increasing for $X>0$, we can replace $X$
by $n$ in~\eqref{eq:loss} to obtain
\[
 \Lambda>\frac{(n-1)n^2}{4(n-1)(n-2)+n}
         \ge\frac{n^2}{4n-6}\ge\frac32 .
\]
The last inequality is equivalent to $(n-3)^2\ge0$.

If $N_{k+1}>0$, then $k+1\le n-1$, so $n\ge5$ and $m\le2n-3$.
Since $2(c+\delta)<1+c$, we have $\Lambda\le(1+c)(N_{k+1}+N_k/2)\le2(1+c)$. Yet
\begin{align*}
 \Lambda
 &>c+\frac{(n-1)n^2}{(4n-6)(n-2)+n}\\
 &\ge c+\frac{n^2}{4n-8}
 \ge c+\frac{25}{12}>2(1+c).
\end{align*}
Indeed, $(4n-8)(n-1)-((4n-6)(n-2)+n)=n-4$, and
$n^2/(4n-8)$ is increasing for $n\ge5$.
\end{proof}

\begin{lemma}\label{lem:two}
The minimal counterexample cannot have $k=2$.
\end{lemma}
\begin{proof}
By~\eqref{eq:rank}, all degrees are at most three, and
$\sum_v(d_v-2)=2$. Thus two vertices $u,w$ have degree three
and the others have degree two. Each component of $G-\{u,w\}$ is a
path, possibly a singleton, since a cycle component could have no
neighbour in $\{u,w\}$. Each path has two edges to $\{u,w\}$, one to
each vertex by Lemma~\ref{lem:nocut}. Counting the edge $uw$ if present
gives three internally disjoint paths from $u$ to $w$. Simplicity forces $n\ge4$.
For $n=4$ the graph is the diamond, for which $f(G)\ge5$.

Suppose $n\ge5$. Deleting $u$ or $w$ leaves a tree. Deleting an
internal vertex of one path leaves a unicyclic graph whose cycle is
the union of the other two paths. Two of the three path lengths have
the same parity, so at most two cycles are odd. Each cycle of length at least
five survives at most $n-5$ deletions. The number of terms receiving
the extra $\delta$ is thus at most both $n-2$ and $2(n-5)$, whence
\begin{equation}\label{eq:upperloss}
 \frac{\Lambda}{n}
 \le c+\frac2n+\delta\min\left\{1-\frac2n,\ 2-\frac{10}n\right\}
 \le \frac5{16}+\frac{3\delta}4<\frac{63}{128}.
\end{equation}
Up to $n=8$ the middle expression is $c+2\delta+(2-10\delta)/n$,
which increases since $\delta>1/5$. From $n=8$ on it is
$c+\delta+(2-2\delta)/n$, which decreases. The last strict inequality
uses $\delta<19/80$.

For the reverse estimate put $T=(D+X)/(n-1)$. The square
$(X-T/2)^2$ gives $X^2/T\ge X-T/4$. Since $m=n+1$,
\eqref{eq:loss} now yields
\begin{align*}
 \Lambda
 &\ge c+X-\frac{2(n+1)(n-2)+X}{4(n-1)}
   =\frac n2-\frac18+\frac{47}{64(n-1)}\\
 &>\frac n2-\frac18+\frac1{2n}
   =\frac{63n}{128}+\frac{(n-8)^2}{128n}.
\end{align*}
This contradicts~\eqref{eq:upperloss}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:ordinary} and~\ref{thm:hermitian}
and Corollary~\ref{cor:ordinary}]
Lemmas~\ref{lem:large} and~\ref{lem:two} exclude every rank in
\eqref{eq:strong}. With trivial attachments $s^+(A)\ge f(G)$.
Taking every base weight equal to one gives the ordinary theorem.
For the remaining rows of Table~\ref{tab:rank} use the bipartite
spectrum of a tree and Corollary~\ref{cor:unicyclic}. A triangle in a
unicyclic graph is its unique cycle.
\end{proof}

\subsection*{Arbitrary phases}

Let $A$ be any zero-diagonal Hermitian matrix with connected
support and edge moduli at least one. Without the triangle condition
the deletion estimate still gives $\min\{s^+(A),s^-(A)\}\ge n-1$.
For unit moduli the argument of
\cite[Theorem~2.1 and Section~3]{ltz} applies with squared absolute
values, as in the unitary case of~\cite[Theorem~6.2]{gain}.
For general moduli we give the short variant below. It uses the
nonedge and cut-vertex reductions of~\cite[Theorem~2.1]{ltz}.

For a graph $G$ let
\[
 f_0(G)=\inf_Z\left(\tr Z+
          2\sum_{uv\in E(G)}(1-\sqrt{Z_{uv}})_+^2\right),
 \qquad s_+=\max\{s,0\},
\]
where $Z$ is real symmetric positive semidefinite, entrywise nonnegative and
zero on distinct nonadjacent pairs. For $Y\succeq0$ in~\eqref{eq:cone}
with $L=A$, start with $Z=(|Y_{uv}|^2)$, a principal submatrix of
$Y\otimes\overline Y$. For each unordered nonedge add
$Z_{uv}(e_u-e_v)(e_u-e_v)^*$, where $e_u$ is a coordinate vector.
This transfers both nonedge entries to the diagonal, preserving
positive semidefiniteness. Thus $\tr Z$ now counts the diagonal and
nonedge terms of $\fnorm{A+Y}^2$. On edges
$|A_{uv}+Y_{uv}|\ge(1-|Y_{uv}|)_+$, so $s^+(A)\ge f_0(G)$.

The proof of~\eqref{eq:global} applies to $f_0$. Indeed, use
$r_v=Z_{vv}$ and $\xi_{uv}=(1-\sqrt{Z_{uv}})_+$ on edges, zero on
nonedges. Testing $Z[S]/(1+h)^2$ gives~\eqref{eq:trial} for $f_0$
since $(1+h-\sqrt{Z_{uv}})_+\le\xi_{uv}+h$ on edges.

We prove $f_0(G)\ge n-1$ by induction on connected graphs. This holds
for one vertex, and for a single edge the objective is at least
$2s^2+2(1-s)_+^2\ge1$ with $s=\sqrt{Z_{12}}$, since $\tr Z\ge2Z_{12}$.
At a cut vertex split $G$ into two connected graphs meeting only there.
The Gram vectors of $Z$ on the two open sides span orthogonal subspaces.
Project the shared vector onto each of these subspaces for the
respective side. All off-diagonal entries within each side are preserved,
and the two new diagonal entries sum to at most the old one. The two
inductive lower bounds therefore add to $n-1$.

Otherwise all deletions are connected. If $f_0(G)<n-1$, induction and
\eqref{eq:global} give, since $D\le n(n-1)(n-2)$,
\[
 n(n-2)\le\sum_v f_0(G-v)
 <(n-1)\frac{D(n-1)}{D+n-1}\le n(n-2).
\]
This contradiction proves the bound. Apply it also to $-A$.

\section{The Randi\'c index}\label{sec:randic}

Return to ordinary graphs. The Randi\'c index is
\[
                 R(G)=\sum_{uv\in E(G)}\frac{1}{\sqrt{d_ud_v}} .
\]
Isolated vertices contribute nothing. The conjecture numbers in
this section refer to the preprint version of~\cite{ea}.

\begin{theorem}\label{thm:ratio}
For every connected graph on $n\ge3$ vertices,
\begin{equation}\label{eq:ratio}
 \frac{2\sqrt{n-1}}{n-3+2\sqrt2}
       \le\frac{\sqrt{s^+(G)}}{R(G)}
       \le\frac{2(n-1)}{n}.
\end{equation}
Equality on the left holds exactly for the path $P_n$ and equality on
the right exactly for the complete graph $K_n$.
\end{theorem}

The lower bound in~\cite[Conjecture~7]{ea} needs the restriction $n\ge3$.
For $K_2$ the ratio is $1$ and the proposed lower bound is
$2/(2\sqrt2-1)>1$. For the upper bound Elphick and Aouchiche gave
a deduction from the square-energy conjecture, now a theorem
of Liu, Tang and Zhang~\cite{ltz}. We give a direct proof.
For the lower bound, the estimate $s^+\ge n-1$ alone, paired with
$2R\le n$, would give only $2\sqrt{n-1}/n$. The extra margin for
nontrees in Table~\ref{tab:rank} supplies the difference.

\begin{proof}[Proof of the lower bound]
For a graph without isolated vertices, expanding squares gives
\begin{equation}\label{eq:defect}
 n-2R(G)=\sum_{uv\in E(G)}
              \left(\frac1{\sqrt{d_u}}-\frac1{\sqrt{d_v}}\right)^2,
\end{equation}
since each vertex contributes $d_v/d_v=1$ to the sum of the two
square terms. If $G$ is a tree, each leaf edge contributes at least
$(1-1/\sqrt2)^2$. There are at least two such edges, distinct since
$n\ge3$. Thus $2R(G)\le n-3+2\sqrt2$. A vertex of degree at least
three forces at least three leaves by the degree sum, so equality
requires a path. On a path the two leaf edges attain the bound and
the other summands vanish. Now use $s^+(G)=n-1$.

For a nontree, Table~\ref{tab:rank} gives $s^+(G)\ge n-\delta>n-1/4$.
Put $\eta=3-2\sqrt2$, so $0<\eta<1/4$. Then
\[
 (n-1/4)(1-\eta/n)^2> n-1/4-2\eta>n-1 .
\]
Together with $2R(G)\le n$ from~\eqref{eq:defect}, this gives
$\sqrt{s^+(G)}/R(G)>2\sqrt{n-1}/(n-\eta)$.
\end{proof}

For the other two inequalities, write $\rho$ for the largest adjacency
eigenvalue. Whenever $m>0$, the Rayleigh quotient at
$(\sqrt{d_v})_{v\in V(G)}$ and Cauchy--Schwarz give the bound
recorded for connected graphs in~\cite[Lemma~1]{ea},
\begin{equation}\label{eq:randic}
       m\rho\ge\sum_{uv\in E(G)}\sqrt{d_ud_v}
                   \ge\frac{m^2}{R(G)} .
\end{equation}
Indeed, the vector has squared norm $2m$, and the middle sum and
$R(G)$ have reciprocal summands.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:ratio}]
Since $\rho\le\sqrt{s^+(G)}$, inequality~\eqref{eq:randic} gives
\[
       \frac{\sqrt{s^+(G)}}{R(G)}
       \le\frac{\rho\sqrt{s^+(G)}}m\le\frac{s^+(G)}m.
\]
The adjacency matrix has trace zero and at least one positive
eigenvalue. Consequently
\[
 s^+(G)\le\left(\sum_{\lambda_j>0}\lambda_j\right)^2
     =\left(\sum_{\lambda_j<0}|\lambda_j|\right)^2
     \le(n-1)s^-(G).
\]
Using $s^++s^-=2m$ gives the right side of~\eqref{eq:ratio}.

Equality forces exactly one positive eigenvalue and $n-1$ equal
negative eigenvalues, say $-\beta$ with $\beta>0$. Then $A(G)+\beta I$
is positive semidefinite of rank one with constant diagonal $\beta$.
Writing it as a vector times its transpose shows that every
off-diagonal entry is nonzero. Thus $G=K_n$. Conversely, $K_n$ has
$s^+=(n-1)^2$ and $R=n/2$.
\end{proof}

For triangle-free graphs without isolates, Elphick, Linz and Wocjan
\cite[preprint, Section~3.1]{elw} proved $\rho^2s^+(G)\le m^2$.
Together with~\eqref{eq:randic} this gives the inequality in
\cite[Conjecture~8]{ea}. Adjoining isolates changes neither $s^+$
nor $R$, so the equality statement must allow them.

\begin{proposition}\label{prop:trianglefree}
Every triangle-free graph satisfies $\sqrt{s^+(G)}\le R(G)$.
If $m>0$, equality holds precisely when the nonisolated vertices induce
a complete bipartite graph. If $m=0$, both sides vanish.
\end{proposition}
\begin{proof}
Suppose $m>0$. Taking entrywise absolute values of an eigenvector in
the Rayleigh quotient gives $|\lambda_j|\le\rho$. No closed walk
of length three exists, so $\tr A(G)^3=0$. Hence
\[
 \rho^3\le\sum_{\lambda_j>0}\lambda_j^3
       =\sum_{\lambda_j<0}|\lambda_j|^3\le\rho s^-(G).
\]
This yields $s^-(G)\ge\rho^2$ and
\[
 \rho^2s^+(G)\le\rho^2(2m-\rho^2)
             =m^2-(m-\rho^2)^2\le m^2.
\]
Now $\sqrt{s^+(G)}\le m/\rho\le R(G)$ by~\eqref{eq:randic}.

Equality gives $\rho^2=m$ and $s^+=s^-=m$. Thus $\rho$ is the only
positive eigenvalue, with multiplicity one. The absolute values of the
negative eigenvalues sum to $\rho$ by zero trace and their squares sum
to $\rho^2$, so there is just one, $-\rho$. The rows at the ends $u,v$
of any edge are independent and span the row space. Reading columns
$v,u$ shows that row $w$ is the sum of row $u$ times $A(G)_{wv}$
and row $v$ times $A(G)_{wu}$. These coefficients cannot both be
one, by triangle-freeness. Thus every nonzero row equals one of the
two spanning rows. Group the corresponding vertices by row equality.
The zero diagonal and $A(G)_{uv}=1$ give no edges within a class and all edges between
classes. Conversely, a complete bipartite graph with part sizes
$r,s\ge1$ has $R=\sqrt{rs}$ and $s^+=rs$, also after adding isolates.
\end{proof}

\section{The optimal gap}\label{sec:constant}

Let $\gamma$ be the infimum of $s^+(G)-n$ over ordinary connected
graphs of cycle rank at least two. Theorem~\ref{thm:ordinary} gives
$\gamma\ge1/16$. To bound $\gamma$ from above, consider graphs with
exactly two simple cycles. This is a proper subclass of the graphs
of rank two, since three internally disjoint paths with common ends
give three cycles. When there are just two cycles we can separate them
at a bridge or at a common vertex. Each then contributes at most the
pentagon bound to the determinant argument.

\begin{proposition}\label{prop:two}
Every connected graph $G$ with exactly two simple cycles satisfies
\[
                     s^+(G)-n>1-2\delta=5-2\sqrt5 .
\]
The infimum over this class is $5-2\sqrt5$.
\end{proposition}

For an ordinary graph $K$ write
$\mathcal D_K(t)=\det(tI+\ii A(K))$ and $\theta_K(t)=\Theta_{A(K)}(t)$.
For a unicyclic graph $K$, move the trees into the attachments as in
Corollary~\ref{cor:unicyclic}. By Lemma~\ref{lem:cycle},
\begin{equation}\label{eq:oneside}
              -\pi/2<\theta_K(t)\le\Phi(t)<\pi/2 .
\end{equation}
Indeed, an even cycle gives zero and a triangle gives a negative
argument. Deleting one vertex leaves a forest or a unicyclic component
and a forest. In the latter case the cycle is unchanged, so the two
arguments before and after deletion have the same weak sign.

\begin{proof}[Proof of the lower bound in Proposition~\ref{prop:two}]
The cycles are edge-disjoint, since otherwise their symmetric difference
would be a nonempty even subgraph containing a third cycle. They have at most one common vertex.
Otherwise an arc between consecutive common vertices on one cycle and
a path between them on the other give a third cycle. Deleting one
edge of each leaves a tree, so $m=n+1$. We prove
$\theta_G(t)<2\Phi(t)$ for all $t>0$.

If the cycles are disjoint, take the first edge $u_1u_2$ of a shortest
path from one to the other, with $u_1$ on the first cycle. This edge
is a bridge, since it belongs to neither cycle. Let $K_1,K_2$ be the
unicyclic components after removing it, with $u_j\in V(K_j)$.
In the determinant a permutation using the bridge uses it as a
transposition, with contribution $+1$. Thus, suppressing $t$,
\[
 \mathcal D_G=\mathcal D_{K_1}\mathcal D_{K_2}
       +\mathcal D_{K_1-u_1}\mathcal D_{K_2-u_2}.
\]
The arguments of the two summands are
$\theta_{K_1}+\theta_{K_2}$ and $\theta_{K_2-u_2}$, since $K_1-u_1$
is a forest. They differ by less than $\pi$, because
$|\theta_{K_1}|<\pi/2$ and
$|\theta_{K_2}-\theta_{K_2-u_2}|<\pi/2$ by~\eqref{eq:oneside}
and the sign rule. The two nonzero summands therefore lie in a
sector of angle less than $\pi$. The argument of their sum lies
between their arguments, strictly if they differ. This choice varies
continuously and tends to zero at infinity, so it equals $\theta_G(t)$. The first argument is at most $2\Phi(t)$ and the
second at most $\Phi(t)$, proving the strict bound.

If the cycles meet at $u$, all edges outside the cycles are bridges.
Split $G$ at $u$ into two unicyclic graphs
$K_1,K_2$, assigning any extra branches at $u$ to either side.
Each $K_j-u$ is a forest. By~\eqref{eq:schur} the two increments
$z_j=x_j+\ii y_j$ at $u$ satisfy $x_j\ge0$ and
$\arg(t+z_j)=\theta_{K_j}(t)$. Thus $y_j\le(t+x_j)\tan\Phi(t)$.
All eliminated determinants are positive, so
\[
 \theta_G(t)=\arctan\frac{y_1+y_2}{t+x_1+x_2}
     \le\arctan(2\tan\Phi(t))<2\Phi(t),
\]
by strict concavity of the arctangent on the positive half-line.
In both cases~\eqref{eq:phase} gives $s^+(G)>n+1-2\delta$.
\end{proof}

Let $J_*$ consist of two disjoint pentagons joined by a bridge, as in
Figure~\ref{fig:cores}. For each integer $r\ge0$, subdivide the bridge
once and join $r$ new leaves to the subdivision vertex. The resulting
graph $G_r$ has $11+r$ vertices and $12+r$ edges. Eliminating the
leaves adds $r/t$ to the diagonal at the new vertex. For fixed $t$
this term eventually dominates the increments from both pentagons.

\Needspace{6\baselineskip}
\begin{proof}[Proof of sharpness in Proposition~\ref{prop:two}]
Put $\mathcal P(t)=t^5+5t^3+5t$ and $\mathcal Q(t)=t^4+3t^2+1$. By the matching
expansion, $\mathcal D_{C_5}(t)=\mathcal P(t)+2\ii$ and
$\mathcal D_{P_4}(t)=\mathcal Q(t)$. The diagonal entry of
$(tI+\ii A(C_5))^{-1}$ at the vertex adjacent to the subdivision
vertex is $\mathcal Q(t)/\mathcal D_{C_5}(t)$ by the cofactor formula.
Eliminating both pentagons and the $r$ leaves gives
\begin{align*}
 \mathcal D_{G_r}(t)
 &=t^r\mathcal D_{C_5}(t)^2
         \left(t+\frac rt+\frac{2\mathcal Q(t)}{\mathcal D_{C_5}(t)}\right)\\
 &=t^r\mathcal D_{C_5}(t)
         \left(\left(t+\frac rt\right)\mathcal D_{C_5}(t)+2\mathcal Q(t)\right).
\end{align*}
The two complex factors on the last line lie in the first quadrant.
Consequently
\[
 \theta_{G_r}(t)=\Phi(t)+
   \arctan\frac{2}{\mathcal P(t)+2\mathcal Q(t)/(t+r/t)} .
\]
For fixed $t>0$ this increases strictly to $2\Phi(t)$ as $r\to\infty$.
By monotone convergence in~\eqref{eq:phase},
\[
 s^+(G_r)-|V(G_r)|\ \downarrow\
          1-\frac4\pi\int_0^\infty t\Phi(t)\dd t=1-2\delta .
 \qedhere
\]
\end{proof}

\begin{remark}\label{rem:finite}
In a numerical comparison of connected simple graphs up to isomorphism,
$J_*$ gave the smallest gap, approximately $0.593874$, among the
$12\,636$ graphs with $m=n+1$, $n\le11$, and the $620$ graphs with
$m=n+2$, $n\le8$, taken together. The enumeration started from
trees, added one edge at a time and removed isomorphic duplicates at
each step. The comparison used isolating intervals for the roots of
the adjacency characteristic polynomials.
\end{remark}

The graph $G_1$ in Figure~\ref{fig:leaf} has twelve vertices and a
smaller gap than $J_*$. More precisely,
\begin{equation}\label{eq:separate}
           s^+(G_1)-12<\frac{59}{100}<s^+(J_*)-10 .
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line width=.75pt,
  vertex/.style={circle,fill=black,inner sep=1.7pt}]
  \foreach \s in {-1,1}{
    \begin{scope}[shift={(\s*1.94,0)},xscale=-\s]
      \draw (0:.84)--(72:.84)--(144:.84)--(216:.84)--(288:.84)--cycle;
      \foreach \a in {0,72,144,216,288}{\node[vertex] at (\a:.84) {};}
    \end{scope}}
  \draw (-1.10,0)--(0,0)--(1.10,0) (0,0)--(0,.95);
  \node[vertex] at (0,0) {};
  \node[vertex] at (0,.95) {};
\end{tikzpicture}
\caption{The graph $G_1$. The new leaf is adjacent to the vertex
subdividing the bridge of $J_*$.}\label{fig:leaf}
\end{figure}

To prove~\eqref{eq:separate}, write $\chi_K(x)=\det(xI-A(K))$ and put
\[
 h_3(x)=x^3-4x-1,\qquad h_5(x)=x^5+x^4-6x^3-5x^2+5x+2 .
\]
Write $D_5=(x-2)(x^2+x-1)^2$ and $D_4=x^4-3x^2+1$ for the
characteristic polynomials of $C_5$ and $P_4$. In $J_*$ the bridge
can only occur as a transposition. In $G_1$ the subdivision vertex
is either fixed or transposed with its leaf or with one of its two
neighbours on the pentagons. A transposition now has weight $-1$.
Expanding gives
\begin{align*}
 \chi_{J_*}(x)&=D_5^2-D_4^2
   =-(x-1)(x^2-x-3)(x^2+x-1)^2 h_3(-x),\\
 \chi_{G_1}(x)&=D_5\bigl((x^2-1)D_5-2xD_4\bigr)
   =-(x-2)(x^2+x-1)^3 h_5(-x).
\end{align*}
The signs of $h_3$ at $2,2.115$ are $-,+$, and those of $h_5$ at
$0.842,1,2.202,3$ are $+,-,-,+$. Descartes' rule of signs gives
at most one and two positive roots, respectively, so these intervals
account for all of them.

\Needspace{7\baselineskip}
These positive roots are the moduli of the negative roots contributed
by $h_3(-x)$ and $h_5(-x)$. The negative root of $x^2+x-1$ has
square $(3+\sqrt5)/2$, and that of $x^2-x-3$ has square
$(7-\sqrt{13})/2$. Since $s^+-n=n+2-s^-$ in rank two,
summing the squares of the negative roots gives
\begin{align*}
 s^+(J_*)-10
 &>12-(3+\sqrt5)-\frac{7-\sqrt{13}}2-2.115^2>\frac{59}{100},\\
 s^+(G_1)-12
 &<14-\frac{3(3+\sqrt5)}2-0.842^2-2.202^2<\frac{59}{100}.
\end{align*}
Here it suffices to use $2.236<\sqrt5<2.237$ and $3.605<\sqrt{13}$.

For the full class we have $1/16\le\gamma\le5-2\sqrt5$.
Does the lower bound $s^+(G)-n\ge5-2\sqrt5$ hold for every
connected graph of cycle rank at least two?


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{4pt}

\bibitem{ahl2}
S.~Akbari, F.-T.~Hu and Y.-Y.~Liu,
\emph{Positive and negative square energies of $2$-connected graphs},
\arxiv{2609.04069} (2026).

\bibitem{ahl}
S.~Akbari, F.-T.~Hu and Y.-Y.~Liu,
\emph{Positive square energy of graphs with minimum degree at least two},
\arxiv{2609.06778} (2026).

\bibitem{akmpz}
S.~Akbari, H.~Kumar, B.~Mohar, S.~Pragada and S.~Zhang,
\emph{Refinement of a conjecture on positive square energy of graphs},
\arxiv{2506.07264} (2025).

\bibitem{ea}
C.~Elphick and M.~Aouchiche,
\emph{Nordhaus--Gaddum and other bounds for the sum of squares of the
positive eigenvalues of a graph}, Linear Algebra Appl. \textbf{530}
(2017), 150--159. \doi{10.1016/j.laa.2017.05.013}.
Preprint \arxiv{1607.08258v2}.

\bibitem{efgw}
C.~Elphick, M.~Farber, F.~Goldberg and P.~Wocjan,
\emph{Conjectured bounds for the sum of squares of positive eigenvalues
of a graph}, Discrete Math. \textbf{339} (2016), no.~9, 2215--2223.
\doi{10.1016/j.disc.2016.01.021}. Preprint \arxiv{1409.2079v2}.

\bibitem{elw}
C.~Elphick, W.~Linz and P.~Wocjan,
\emph{Two conjectured strengthenings of Tur\'an's theorem},
Linear Algebra Appl. \textbf{684} (2024), 23--36.
\doi{10.1016/j.laa.2023.12.010}. Preprint \arxiv{2101.05229v3}.

\bibitem{gain}
L.~Eriksson,
\emph{Signed, complex Hermitian, and non-Abelian Bollob\'as--Nikiforov
and square-energy laws: Hopf--Lorentz duality, universal odd-cycle
complement breakdown, the 0.17\% golden-ratio corridor, and the
generalized Bloch-sphere rank staircase},
\href{https://airr.science/papers/ARR-2026-5Q25RX68VD801954/versions/v1/}%
{AIRR working paper ARR-2026-5Q25RX68VD801954} (2026).

\bibitem{hh}
F.-T.~Hu and X.~Han,
\emph{From the square-energy conjecture to signed graphs: sharp bounds
for positive square energy}, \arxiv{2608.18492} (2026).

\bibitem{hlw}
F.-T.~Hu, Y.-Y.~Liu and Y.~Wang,
\emph{Extremal graphs for a conjecture on the square energy of graphs},
\arxiv{2608.17329} (2026).

\bibitem{ltz}
Y.~Liu, Q.~Tang and S.~Zhang,
\emph{The positive and negative square-energy conjecture},
\arxiv{2607.18031} (2026).

\bibitem{nz}
B.~Ning and J.~Zeng,
\emph{A proof of a conjecture on positive and negative square energies
of unicyclic graphs}, \arxiv{2605.24668} (2026).

\bibitem{zhang}
S.~Zhang, \emph{Extremal values for the square energies of graphs},
\arxiv{2409.15504v2} (2024).

\end{thebibliography}
\end{document}